\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=22mm,bottom=22mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath,microtype}
\usepackage{xcolor,fancyhdr,titlesec,tikz}
\definecolor{ink}{HTML}{182F43}
\definecolor{sea}{HTML}{006660}
\definecolor{copper}{HTML}{AC4B1E}
\definecolor{blue}{HTML}{3655AB}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={The first non-Gaussian correction for four spins in the critical four-dimensional Ising model},pdfauthor={K. Hübner},pdfsubject={Mathematical physics}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{11pt plus 2pt minus 1pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 1pt}{4pt}
\titlespacing*{\paragraph}{0pt}{7pt}{.6em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\av}[1]{\langle #1\rangle}

\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 1pt}
\thispagestyle{plain}
\noindent{\LARGE\color{ink}\bfseries The first non-Gaussian correction for four spins\\in the critical four-dimensional Ising model\par}
\vspace{10pt}
\noindent{\large\bfseries K. H\"ubner}\quad
{\small\href{mailto:k.a.huebner@web.de}{k.a.huebner@web.de}
\quad\textbar\quad
\href{https://orcid.org/0009-0001-6425-9527}{ORCID 0009-0001-6425-9527}}\par
\vspace{6pt}
\begin{abstract}
We determine the leading error in the Gaussian prediction for four-spin correlations in the critical Ising model on the four-dimensional cubic lattice. Assuming the subcritical estimates in Zahid's preprint, we prove that when all six distances grow in proportion to $L$, the relative deficit is asymptotic to a shape-dependent coefficient divided by $\log L$. We recover the leading coefficient for four prescribed sites even though the available lower estimate averages over two of them. Independently of the lattice assumptions, we prove that the coefficient attains its global maximum of $0.2604341376\ldots$ precisely at regular tetrahedra and their conformal images. It is about $27\%$ larger there than at a square. We give two-sided bounds on the quadratic loss near the maximum.
\end{abstract}

\section{Where is the Gaussian prediction least accurate?}

In a Gaussian field, pair correlations determine the four-point function. In the critical Ising model on $\Z^4$, Aizenman and Duminil-Copin~\cite{ADC} proved that subsequential scaling limits of spin fluctuations are Gaussian. For four distant sites, how large is the remaining discrepancy, and how does it depend on their shape?

In a finite box $\Lambda\subset\Z^4$ the spins $\sigma_v=\pm1$ have zero-field weight
\[
 \exp\left(\beta\sum_{\{u,v\}\subset\Lambda:\,|u-v|_2=1}\sigma_u\sigma_v\right)
\]
with each bond counted once. Let $\beta_c$ be the onset of positive spontaneous magnetization in the plus state. In the infinite-volume free state at $\beta_c-t$ write
\[
 G_t(y)=\av{\sigma_0\sigma_y},\qquad G_{4,t}(X)=\Big\langle\prod_{i=1}^4\sigma_{X_i}\Big\rangle,\qquad
 X=(X_1,X_2,X_3,X_4).
\]
The Gaussian prediction $W_t$ sums over $12\mid34,13\mid24,14\mid23$. We also use the half deficit $I_t$.
\[
 W_t(X)=\sum_{ij\mid kl}G_t(X_i-X_j)G_t(X_k-X_l),\qquad
 I_t(X)=\tfrac12(W_t(X)-G_{4,t}(X)).
\]

\begin{theorem}\label{thm:main}
Assume the estimates of~\cite{Z} listed in Sections~\ref{sec:input}--\ref{sec:pair} for the lattice limit only.
Let $X_i=X_i(L)\in\Z^4$ with $X_i/L\to x_i$ as $L\to\infty$, where $x_1,\ldots,x_4\in\R^4$ are distinct. Set $Q_L=G_{4,0}(X)/W_0(X)$. Write $d_{ij}=|x_i-x_j|_2$ for Euclidean distances and
\[
  (Y_1,Y_2,Y_3)=\big((d_{12}d_{34})^{-2},(d_{13}d_{24})^{-2},(d_{14}d_{23})^{-2}\big),
  \qquad S=Y_1+Y_2+Y_3.
\]

We obtain
\begin{equation}\label{eq:star}
 \lim_{L\to\infty}(\log L)(1-Q_L)
 =\mathcal C(x_1,x_2,x_3,x_4)
 :=\frac{1}{3\pi^2 S}\int_{\R^4}\prod_{i=1}^4 |x_i-v|_2^{-2}\,d^4v .
\end{equation}
Convergence to $\mathcal C(X/L)$ is uniform on compact sets off the diagonals. The sharp maximum is
\begin{equation}\label{eq:max}
 \mathcal C_*=\frac{4}{9\sqrt3}\operatorname{Cl}_2(\pi/3)
 =0.26043413763216209895\ldots,
 \qquad \operatorname{Cl}_2(\theta)=\sum_{k\ge1}\frac{\sin(k\theta)}{k^2}.
\end{equation}
It occurs precisely when $Y_1=Y_2=Y_3$, equivalently on the conformal orbit of a regular tetrahedron. More precisely, for $V=\sum_{i<j}(Y_i-Y_j)^2$,
\begin{equation}\label{eq:stab}
 \frac{V}{18 S\max_i Y_i}\ \le\ \mathcal C_*-\mathcal C\
 \le\ \frac{V}{18 S\min_i Y_i}.
\end{equation}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,pt/.style={circle,fill=ink,inner sep=1.95pt},line width=1.2pt,line cap=round]
\begin{scope}[xshift=-5.0cm]
\coordinate (a) at (-1.71,0.35); \coordinate (b) at (1.65,0.78);
\coordinate (c) at (0.25,-0.65); \coordinate (d) at (-0.32,1.73);
\fill[sea!5] (a)--(c)--(d)--cycle;
\fill[blue!6] (b)--(c)--(d)--cycle;
\draw[sea,densely dashed] (a)--(b);
\draw[blue] (a)--(c) (b)--(d);
\draw[copper] (a)--(d) (b)--(c);
\draw[sea] (c)--(d);
\foreach \p in {a,b,c,d}\node[pt] at (\p) {};
\node[below,font=\small\bfseries] at (0,-.8) {Regular tetrahedron};
\node[below,font=\small,text=sea] at (0,-1.23) {$0.260434\ldots$};
\end{scope}
\begin{scope}
\coordinate (e) at (0,.15);\coordinate (f) at (0,1.75);
\coordinate (g) at (-1.38564,-.65);\coordinate (h) at (1.38564,-.65);
\draw[sea] (e)--(f) (g)--(h);
\draw[blue] (e)--(g) (f)--(h);
\draw[copper] (e)--(h) (f)--(g);
\foreach \p in {e,f,g,h}\node[pt] at (\p) {};
\node[below,font=\small\bfseries] at (0,-.8) {Triangle and center};
\node[below,font=\small,text=sea] at (0,-1.23) {$0.260434\ldots$};
\end{scope}
\begin{scope}[xshift=5cm]
\coordinate (j) at (-1.14,-.6);\coordinate (k) at (1.14,-.6);
\coordinate (l) at (-1.14,1.68);\coordinate (m) at (1.14,1.68);
\draw[blue] (j)--(l) (k)--(m);
\draw[copper] (j)--(k) (l)--(m);
\draw[sea] (j)--(m) (k)--(l);
\foreach \p in {j,k,l,m}\node[pt] at (\p) {};
\node[below,font=\small\bfseries] at (0,-.8) {Square};
\node[below,font=\small,text=sea] at (0,-1.23) {$0.205376\ldots$};
\end{scope}
\end{tikzpicture}
\caption{Each color pairs opposite edges. Their length products agree for the regular tetrahedron and for an equilateral triangle with its center. In a square the diagonal product is twice either side product. The numbers give the coefficient in~\eqref{eq:star}.}\label{fig:geometry}
\end{figure}

In three dimensions the ratio itself distinguishes shapes~\cite{RSZ,three}. Here every separated shape gives $Q_L\to1$. It is the coefficient of $1/\log L$ that distinguishes them. Near equality the loss in this coefficient is $(1/6+o(1))V/S^2$ by~\eqref{eq:stab}.

\paragraph{What must be recovered from the integrated estimate.}
The improved tree bound of~\cite{ADC} suppresses four-point connections by a power of the bubble sum. The estimates in~\cite{DCP,Panis} control the scale of a pair. Zahid~\cite{Z} derives logarithmic asymptotics for bulk quantities. His identity (13.3) and its upper bound keep all four sites fixed, but his lower estimate uses (13.4), which sums over two of them. A small error after summation could conceal a large relative error for one quartet.

Section~\ref{sec:pair} derives the critical pair amplitude. Sections~\ref{sec:exterior}--\ref{sec:pins} keep a local disconnection event when estimating distant encounters. This makes the error small relative to the contribution we seek and proves~\eqref{eq:star}. Section~\ref{sec:shape} proves the shape comparison directly. The triangle integral is classical~\cite{DT}, and the tetrahedral value agrees in magnitude with the first-order Wilson--Fisher correction in $4-\epsilon$ dimensions normalized by the Wick sum~\cite[(4.7)]{BDH}.

\section{Subcritical inputs and current conventions}\label{sec:input}

Write $|y|$ for the maximum norm, $B_r=\{y:|y|\le r\}$ for a lattice box and $|y|_2$ for the Euclidean norm. For $t>0$ put
\[
 T=\log(1/t),\quad x=\chi_t=\sum_yG_t(y),\quad B=B(t)=\sum_y G_t(y)^2,\quad
 g=x^{-4}\sum_{a,b,c}I_t(0,a,b,c).
\]
We use $x$ to parametrize temperature. In the normalization of \texttt{IsingLattice.main}~\cite{Zcode}, the inputs from~\cite[Propositions~14.2, 16.2, 16.5 and Theorem~17.1]{Z} as $t\downarrow0$ are
\begin{equation}\label{eq:scalar}
 \frac{\sum_y y_1^2G_t(y)}{x^2}\to D,\qquad
 x\sim C_\chi t^{-1}T^{1/3},\qquad
 \frac BT\to b=\frac{1}{4\pi^2D^2},\qquad Bg\to\frac13 ,
\end{equation}
where $D,C_\chi>0$. Here $g$ uses the half deficit. We also need spatial estimates.

\begin{lemma}[Pair bounds]\label{lem:pair}
Uniformly up to criticality,
\[
 0\le G_t(y)\le C(1+|y|)^{-2},\qquad
 |G_t(y+u)-G_t(y)|\le C|u|\,|y|^{-3}\quad (1\le 4|u|\le |y|).
\]
\end{lemma}
\begin{proof}
These are the pointwise infrared bound and the difference estimate in~\cite[Section~2, in particular (2.12)]{Z}. The latter uses coordinate reflections to bound a unit difference by the axial one at a comparable radius. The estimates pass to $t=0$ since the free correlation is the increasing limit of the finite-box correlations, and the two increasing limits in box size and inverse temperature commute.
\end{proof}

A current on a graph $\mathcal D'$ assigns counts $n_f\ge0$ to bonds of strength $J_f\ge0$. Sources are the odd-degree vertices, counting multiplicity. For prescribed sources give each current mass
$\prod_f(J_f^{n_f}/n_f!)/Z_{\mathcal D'}$, where $Z_{\mathcal D'}$ sums the numerator over sourceless currents. Total mass for sources $p,y$ is $G_{\mathcal D'}(p,y)$. Repetitions cancel, but a deleted endpoint gives zero mass. Paths use occupied bonds. To switch two currents, interchange colors of labeled copies along a path chosen from their sum alone. This preserves weight and makes the switch reversible~\cite[Lemma~3.3, (3.6)]{ADC}.

We work first in finite free boxes. For fixed $t$, prescribing finitely many counts leaves a correlation on the remaining graph and a partition function ratio. Both converge by free exhaustion, the latter by integrating bounded bond correlations.

\begin{lemma}[Monotonicity]\label{lem:mon}
For any four labels, increasing ferromagnetic strengths makes $I$ nondecreasing. Deleting vertices can only decrease $I$.
\end{lemma}
\begin{proof}
This is the fourth-order case of the Ursell inequality of Camia, Jiang and Newman with its correction~\cite{CJN,CJNe}. See also the direct proof in~\cite[Proposition~3.4]{Z}. Isolate deleted sites first, then use nonnegativity if a label is removed. The finite inequalities pass to free limits.
\end{proof}

An \emph{arm} $\mathcal W_{\mathcal D'}^{p h_Y}$ sums the mass for sources $p,y$ over $y$ with weight $h_Y(y)$. We use either $h=1/x$ or $\mathbf1_{\{y=y_*\}}/G_t(y_*)$ with $G_t(y_*)\ge c|y_*|^{-2}$ and $|y_*|\ge t^{-1/2}T^{-9}$. Keep these weights fixed under changes of couplings. Set
\[
 H=T^\lambda,\qquad R_i=\lfloor\exp(T/2-iH)\rfloor,\qquad 0<\lambda\le 1/100.
\]
Only fixed positive offsets $i$ are used. Every smaller radius $m$ and larger radius $R$ at distinct offsets have $\log(R/m)\asymp T^\lambda$. Write $E$ for any error of size $O_M(T^{-M})$ for every fixed $M$, with constants allowed to depend on the offsets. Denote the edges inside $B_m$ by $\mathcal I_m$ and those with both ends outside $B_R$ by $\mathcal O_R$.

\begin{lemma}[Transmission, {\cite[Theorem~6.2]{Z}}]\label{lem:ann}
Reduce strengths arbitrarily inside $B_m$ and outside $B_R$ to obtain ${\mathcal D}'$, and call the graphs with just the inner or just the outer changes ${\mathcal D}_-$ and ${\mathcal D}_+$ respectively. For $p,a\in B_m$,
\[
 \mathcal W_{{\mathcal D}'}^{p h_Y}\big|_{\mathcal I_m,\mathcal O_R}
 =\mathcal W_{{\mathcal D}_-}^{p h}\big|_{\mathcal I_m}\otimes
   \mathcal W_{{\mathcal D}_+}^{a h_Y}\big|_{\mathcal O_R}+O_{\rm TV}(E).
\]
The total variation error is absolute. The exterior observation may retain the terminal label at its actual site. See also \texttt{Grid.paper\_gap}~\cite{Zcode}.
\end{lemma}
\begin{proof}
In~\cite[(6.4)]{Z}, $\log R\sim T/2$, the logarithmic gap is at least a constant times $(\log R)^\lambda$, and $R$ is below $t^{-1/2}T^{-4}$ eventually. The stated error is bounded by $C\exp(-cT^{\lambda/4})$. The change of exterior root is allowed since $\log(R/(1+|a|))$ is at least a fixed proportion of the gap. The hypotheses on fixed terminals are stronger than the lower bound required there. The inner factor uses the uniform terminal in both cases.
\end{proof}

\begin{lemma}[Localization and separated changes]\label{lem:loc}
On any common graph obtained by reducing strengths, the following statements hold at radii $m<R$ of distinct fixed offsets for starts in $B_{m/2}$.
\begin{enumerate}
\item In a single arm, membership in the start component for all sites of $B_m$ can be read using paths inside $B_R$ except for mass $E$. The same holds for a sum with an independent sourceless current or a second arm from the same start.
\item In the sum of two arms, except for mass $E$, every component restricted to the annulus $[m,R]$ that meets both levels $2m$ and $R/2$ touches at least one of the two full single-current source components. In one color the analogous crossing belongs to its own source component, up to the same error.
\item For a nonnegative test of edge counts, reducing strengths a fixed logarithmic gap away increases its unnormalized arm mass by at most a factor $1+O(E)$. Here the test and the reductions lie on opposite sides of such an annulus. The test may also be supported both inside and outside, with changes between the two supports separated from each by such a gap.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first part discard labels in $B_{4R}$, of mass $O(R^2/x)=E$ by Lemma~\ref{lem:pair} for $h$ and absent for a fixed label. The full terminal mass from any point of $B_{2R}$ is bounded by the pair bounds and the fixed-label hypothesis. Apply~\cite[Corollary~5.4]{Z}. Its error is a logarithmic factor times $(m/R)^{1/2}$. The second assertion follows from~\cite[Lemma~5.3]{Z}, whose bound on the number of exceptional components is a logarithmic factor times $(m/R)^2$ times the unrestricted arm masses. For a single color expose the source component and add a sourceless copy on its complement. One may use an intermediate annulus for a crossing of the entire gap.

For the last assertion use~\cite[(6.1) and Lemma~6.1]{Z}. For observed edges $U$ and changed edges $V$ the cost is bounded by
$Z_{{\mathcal D}'}Z_{{\mathcal D}'-U-V}/(Z_{{\mathcal D}'-U}Z_{{\mathcal D}'-V})$ on the graph before the changes. This follows by fixing the observed counts, then using Griffiths monotonicity on the residual source correlation. The ratio is at most $1+O(E)$ by the annulus estimate. Split $U$ into the inner and outer sets and telescope the ratio to cover two supports. These bounds are uniform over previous reductions. The one-bond margins of deleted vertices are absorbed by the gaps.
\end{proof}

\section{The critical pair amplitude}\label{sec:pair}

Zahid~\cite[Theorem~14.1 and qualification on p.~69]{Z} proposes a pointwise equivalent with a rate. We derive the equivalent without a rate, avoiding inversion at high frequencies.

\begin{proposition}\label{prop:pair}
As $|y|\to\infty$, uniformly in direction,
\begin{equation}\label{eq:pair}
 G_0(y)\sim A|y|_2^{-2},\qquad A=\frac1{2\pi^2D}.
\end{equation}
\end{proposition}
\begin{proof}
For $\widehat G(k)=\sum_y G(y)e^{ik\cdot y}$ and bounded $x|k|_2^2$, we use~\cite[(14.15)]{Z},
\[
  x^{-1}\widehat G_t(k)=(1+Dx|k|_2^2/2)^{-1}+o(1),
\]
where the error is uniform. Choose $e$ uniformly among the eight neighbors of zero. Independently given $e$, take two full arms from $0,e$ with terminal weight $1/x$. Let $\nu$ be the law of the endpoint difference and $\mu$ its law conditional on disconnection of the starts in the sum. For $0\le f\le1$,
\begin{equation}\label{eq:bounded}
 \frac{d}{dx}\sum_y f(y)G_t(y)=\mu f,\qquad
 \mu f\le 2\nu f+C T^{-99/50}.
\end{equation}
For the identity, switching gives two disconnected assignments per differentiated bond. Translate the bond to zero, sum both orientations and divide by $d\chi/d\beta$~\cite[(3.14)--(3.15), (13.11)]{Z}. The inequality uses~\cite[(14.9)--(14.10), Proposition~14.3 and Section~17]{Z}. The hypotheses for (14.15) in Proposition~14.2 there include (14.10) and the one-coordinate fourth moment bound $O(x^3)$.

Set $n=\log L$. At $x=mL^2$ for fixed $m>0$, the finite measure
$L^{-2}\sum_y G_t(y)\delta_{y/L}$ has mass $m$ and limiting Fourier transform $m/(1+mD|p|_2^2/2)$ at $p$. Such a temperature exists by continuity and strict increase of susceptibility in $\beta$ below criticality and~\eqref{eq:scalar}. The continuity theorem gives weak convergence to the measure with density
\[
 K_m(v)=\int_0^\infty e^{-s/m}(2\pi Ds)^{-2} e^{-|v|_2^2/(2Ds)}\,ds .
\]
As $m\to\infty$ these densities increase to $A|v|_2^{-2}$ by direct integration.

To compare with the critical measure, test against $0\le f\le1$ continuous and supported in a fixed ball. Write $f_L(y)=f(y/L)$. At $x=L^2 z$, $1\le z\le n^{3/2}$, we have $T\sim2n$ uniformly by~\eqref{eq:scalar} and
\[
 \nu f_L\le C_f z^{-2}(1+\log z).
\]
Indeed the two arguments of $G_t$ in the unrestricted sum differ by at most $c_fL$. Within $2c_fL$ of the origin both sums together cost $O_f(L^4)$ by Lemma~\ref{lem:pair}. Beyond this radius, the arguments have comparable norm. Each dyadic shell out to $\sqrt x$ costs $O_f(L^4)$ by the same lemma. Beyond the larger radius use $C/x$ for one factor and sum the other at cost $x$, with $O_f(L^4)$ choices of the difference. Divide by $x^2$.

Integrating~\eqref{eq:bounded} in $z$ from $m\ge1$ to $n^{3/2}$ bounds the change in the rescaled test by
\[
 C_f(1+\log m)/m+O_f(n^{3/2-99/50}).
\]
At the upper endpoint $tL^2=O(n^{1/3-3/2})$. As in~\cite[(3.24)]{Z}, the two cross products bounding each bond derivative give $|\partial_s G_s(y)|\le 8B(s)$ by Cauchy--Schwarz. Hence $0\le G_0(y)-G_t(y)\le Ct(1+T)$ uniformly, so the final change of rescaled test is $O_f(n^{-1/6})$. Sending $L$ to infinity first and then $m$ proves vague convergence at criticality.

Finally, on any compact annulus the mesh values $L^2G_0(y)$ at $y/L$ are uniformly bounded and equicontinuous by Lemma~\ref{lem:pair}. Along any sequence $y/L\to v\ne0$, averaging in a small ball about $v$ gives the limit $A|v|_2^{-2}$ by vague convergence and then shrinking the ball. Compactness of the unit sphere proves uniformity.
\end{proof}

\section{Exterior connections}\label{sec:exterior}

For uniform weights $h$ there is no restriction on the terminals. For prescribed terminals $\mathbf y=(y_1,\ldots,y_4)$ use the weights of Section~\ref{sec:input} and require
\begin{equation}\label{eq:band}
 \begin{gathered}
 t^{-1/2}T^{-9}\le |y_j|\le t^{-1/2}T^9,\qquad
 |y_j-y_k|\ge t^{-1/2}T^{-9}\quad(j\ne k),\\
 G_t(y_j)\ge c|y_j|^{-2}.
 \end{gathered}
\end{equation}
Write $G=G_t$. On the full graph an arm from $p\in B_{R_i}$ has mass one for $h$. For $\mathbf y$, Lemma~\ref{lem:pair} gives
\begin{equation}\label{eq:move}
 \frac{G(y_j-p)}{G(y_j)}=1+O(R_i/|y_j|)=1+E
\end{equation}
even though the normalizing denominator stays fixed at the origin. We normalize to probabilities on the full graph at this cost. On reduced graphs we keep the original weights. A coincident terminal and start give empty boundary with the start still marked.

A \emph{supplemented} arm includes an independent sourceless current. Its component is the component of its start in the sum. For two arms write $\mathcal W$ for their joint mass, $A_s$ for disconnection of the starts in the sum inside $B_s$, and $A_\infty$ for global disconnection.

\begin{lemma}\label{lem:displaced}
There exists $\delta>0$ such that, for
$0<\lambda<\min(1/100,\delta/2)$ and $a=R_k e_2$, $\bar a=-a$,
two independent supplemented arms on the full graph, starting at
$a,\bar a$ and having different arm indices, satisfy
\begin{equation}\label{eq:disp}
 \Pr(\text{their components meet})=O_k(T^{-\delta/2}).
\end{equation}
This holds for either choice of weights. The same bound holds for
connection of the starts in the sum of two unsupplemented arms,
and for intersection of two independent components each generated
by two arms from a common start, one pair at $a$ and one at $\bar a$,
using four different arm indices.
\end{lemma}

\begin{proof}
Let $r=\lfloor t^{-1/8}\rfloor$. For four fixed endpoints separated by more than $2r$, let $N$ count the common sites of two supplemented components. The intersection estimate of~\cite[Proposition~6.1 and Lemma~4.2]{ADC}, in the form~\cite[Proposition~6.2, (6.9)--(6.10)]{PTriv}, gives
\[
 \Pr(N>0)\le CT^{-\delta}\mathbb E N
\]
for some $\delta>0$. We detail the scales because a bound only on the spin cumulant would not suffice.

First, the sharp length of~\cite{PTriv} exceeds $r$. Otherwise a set of diameter at most $2r$ with exit sum less than $1/2$ gives $x\le(4r+1)^4+x/2$ by summing Simon--Lieb, contradicting~\eqref{eq:scalar}. The axial exponential length $\xi$ in~\cite[(1.19)]{ADC} also exceeds $r$. Axial supermultiplicativity and coordinate monotonicity give $G(v)\le e^{-|v|/\xi}$, so $x\le C(1+\xi)^4$.

Next $\sum_{B_{r-1}}G_t^2\ge c_1 T$. Indeed $G_t\ge G_s$ for $s=t^{1/5}$, the bubble at $s$ is asymptotic to $bT/5$, and its tail is $O(\chi_s/r^2)=o(1)$ by Lemma~\ref{lem:pair}. Thus the bubble scales of~\cite[(6.1)--(6.3)]{ADC} give $K=\max\{j:\ell_j<r\}-1\ge c_2\log T$, leaving $\ell_{K+1}$ available. The bubble at $r-1$ is at most a fixed multiple of that at $\ell_{K+1}$.

Explicitly, switching at a common site gives four arms there without changing either sum. The cited covering and clustering estimates give $\Pr(0<N<2^{\delta_0 K/5})\le2^{-\delta_0 K}\mathbb E N$ for some $\delta_0>0$. Count annuli $1,\ldots,K$, decreasing $\delta_0$ to absorb one initial annulus. Markov's inequality above this threshold proves the stated saving.

For $h$, separation fails with probability $O(r^2/x)=E$ by the pair bound on balls of radius $2r$. On the remaining event, use the unrestricted first moment. Switching at a visit gives
\[
 \mathbb E N=\sum_v G(v-a)G(v-\bar a)=O_k(1+H+\log T).
\]
Each ball of radius $R_k$ about a start and each subsequent dyadic shell up to $2\sqrt{x}$ cost $O(1)$. Beyond this, bound one factor by $C/x$ and sum the other.

For $\mathbf y$ the required separation is automatic. The visit probability
on the first arm is
\[
 \frac{G(v-a)G(v-y_j)}{G(y_j-a)}
 \le C\big((1+|v-a|)^{-2}+(1+|v-y_j|)^{-2}\big)
\]
by \eqref{eq:band}, \eqref{eq:move} and the triangle inequality.
Multiply by the analogous bound for the other arm. Within radius
$10F$, $F=t^{-1/2}T^9$, each product has poles at distance
$d\ge R_k$. The two balls of radius $d/2$ cost $O(1)$, and
the remaining shells cost $O(1+\log(10F/d))$. Farther out use
$CF^2|v|^{-4}$ for each visit probability, with total product sum
$O(1)$. This gives the same bound on $\mathbb E N$ and proves
\eqref{eq:disp} with the stated choice of $\lambda$.

We record two component identities to justify the other assertions.
For specified pairs $pq$ and $uv$ in a graph ${\mathcal D}$, the mass of
connection of their starts, before terminal weights, is
\begin{equation}\label{eq:loss}
 I_{\mathcal D}(p,q,u,v)=
 \int \big(G_{\mathcal D}(u,v)-G_{{\mathcal D}-C}(u,v)\big)\,d\mathcal W_{\mathcal D}^{pq,\emptyset}(C),
\end{equation}
where $C$ is the supplemented $pq$ component. Indeed, switching
identifies the connection mass with the half deficit. On disconnection,
exposing the first component leaves the second correlation on its
complement, which gives \eqref{eq:loss} by subtraction
\cite[(3.13)]{Z}.

For a finite target $S$, expose the components meeting $S$ in a double sourceless current and call the remainder $\mathcal D'$. Let $m_j,m'_j$ be the masses of arm $j$ on $\mathcal D,\mathcal D'$ respectively. Summing residual currents, avoidance of $S$ by both start components has mass $\mathbb E(m'_1m'_2)$ and avoidance by a supplemented arm has mass $\mathbb E m'_1$. Since $\mathcal D'\subset\mathcal D-S$, the supplemented hit mass bounds the loss upon deleting $S$. With~\eqref{eq:loss} this proves the unsupplemented assertion. Also
\[
 m_1m_2-m'_1m'_2\le m_2(m_1-m'_1)+m_1(m_2-m'_2).
\]
For a common start this bounds a hit of any independent target by
the sum of the two supplemented hit probabilities after normalization.
Apply this once to each pair and use \eqref{eq:disp}.

For free exhaustion at fixed $t$, a supplemented arm $pq$ visits $v$ with mass $G_{\mathcal D}(p,v)G_{\mathcal D}(v,q)$ before weighting. Its full-graph majorant is summable in $v$, also after summing $q$ with weight $1/x$. The preceding inequality with $S=\{v\}$ gives tightness of both start components. Since the labels also have summable bounds, one may restrict to finite sets before taking limits. This covers random finite sets of holes as well.
\end{proof}

\begin{lemma}\label{lem:detector}
Let $m<l<M<R$ have distinct fixed offsets and the starts be in
$B_{m/2}$. Let $O$ require a crossing from $m$ to $l$ in each
color and a path in their sum joining the two crossings, all on
vertices of radius at least $m$. Under either weighting, on any
common reduced graph,
\begin{equation}\label{eq:detector}
 \mathcal W(A_\infty\cap O)+
 \mathcal W((A_R\setminus A_\infty)\setminus O)=E .
\end{equation}
\end{lemma}

\begin{proof}
We give the argument of \cite[Lemma~13.2]{Z} to specify its use
with fixed terminals. Labels in $B_{4R}$ have mass $O(R^2/x)=E$
for $h$ and are absent for $\mathbf y$. By Lemma~\ref{lem:loc}, each
single-color crossing belongs to its source component except for
mass $E$. This proves the first bound.

For the second, consider a segment in the sum from $m$ to $R$
staying between these radii. Its crossing of the middle annulus
from $2l$ to $M/2$ lies in a component of the sum restricted to
$[l,M]$ meeting a single-color source component, except for mass $E$.
By Lemma~\ref{lem:loc} the contact connects in that color to its
root inside $B_R$. Stopping this connection at its first hit of
$m$ supplies a crossing joined to the segment in the exterior.
On $A_R$ the root thus assigned to the segment is unique. The
exceptions just excluded concern the entire annulus and all contacts.

On $A_R\setminus A_\infty$, take a connecting path. List its excursions
outside $B_{m-1}$ reaching radius $R$. Give each excursion the two
root labels obtained by following it from either end to radius $R$.
Successive excursions have matching adjacent labels because the
intervening path lies in $B_R$. The initial and final labels differ,
so some excursion has unequal labels. It witnesses $O$.
\end{proof}

\section{From the integrated response to four specified sites}\label{sec:pins}

Deleting the first current component changes the correlation of the other pair. Mark the site responsible for each increment of this change. We will show that after removing the four pair factors at a mark, the remaining coefficient is asymptotic to $g$.

\subsection{The charge at a site}

Use $\rho=\mathbf y$ or $h$, allowing arbitrary prescribed sites in this subsection.
Let $P$ be the component of zero in the sum of two independent
arms from zero with labels $1,2$ on the full graph. Write
$P_-=\{v\in P:v<_{\rm lex}0\}$. In ${\mathcal D}_\infty$ delete $P_-$ and
in ${\mathcal D}_i$ delete just $P_-\cap B_{R_i}$. In either graph set all
surviving bonds at zero to strength $u\in[0,\beta_c-t]$.

On a graph ${\mathcal D}$ so obtained let $J_{\mathcal D}^s(p,q)$ be the mass of $A_s$
for independent arms with labels $3,4$ starting at $p,q$ respectively.
We call these the contact arms. A missing start gives zero. Define
\[
 \mathcal J_\rho({\mathcal D},s)=\mathbb E_\rho
 \int_0^{\beta_c-t}\sum_{e\sim 0}
       \big(J_{\mathcal D}^s(0,e)+J_{\mathcal D}^s(e,0)\big)\,du ,
\]
where the expectation is over $P$. Set
\[
 \Gamma(\rho)=\mathcal J_\rho({\mathcal D}_\infty,\infty),\qquad
 w_i(\rho)=\mathcal J_\rho({\mathcal D}_i,R_{i+10}),\qquad w_i=w_i(h).
\]
These quantities are bounded uniformly even for arbitrary fixed
terminals outside \eqref{eq:band}, since
$G(y-e)/G(y)\le 1/G(e)$ by Griffiths' inequality and $G(e)$ is
bounded away from zero.

\begin{lemma}\label{lem:charge}
For distinct sites $X_1,\ldots,X_4$ and $\mathbf y(z)=(X_j-z)_{j=1}^4$,
\begin{equation}\label{eq:charge}
 I_t(X)=\sum_z\Gamma(\mathbf y(z))\prod_{j=1}^4G_t(X_j-z),
 \qquad g=x^{-2}+\Gamma(h).
\end{equation}
\end{lemma}

\begin{proof}
Following \cite[\S\S 10.1, 12.1]{Z}, telescope the loss of the
second correlation in \eqref{eq:loss} by deleting the sites of
the first component in lexicographic order. At a site $z$ of that
component switch the visit, producing two arms from $z$ to $X_1,X_2$
with the component unchanged. Translate $z$ to zero. The earlier
holes are exactly $P_-$. The loss due to deleting zero is obtained
by restoring its incident bonds from strength zero, with the
additional contribution $\mathbf 1_{\{X_3=X_4=z\}}$ from the
isolated site. Indeed the derivative of the second correlation
with respect to bond $0e$ is the sum of the two disconnected
assignments. This follows by subtracting the half deficit from
each of the two cross products, which gives the bond covariance
upon addition. The isolated contribution vanishes for distinct
sites. Extracting the four full correlations gives the first identity.

For the second, fix $X_1=0$ and sum the other three sites with
the overall factor $x^{-4}$. The change of variables
$(z,X_2,X_3,X_4)\mapsto(-z,X_2-z,X_3-z,X_4-z)$ is bijective.
Thus all four translated labels have weight $1/x$. The isolated
contribution fixes the last two labels to zero and gives $x^{-2}$.
All sums of charges are nonnegative, and the exhaustion argument
in Lemma~\ref{lem:displaced} applies at fixed $t$.
\end{proof}

\subsection{Comparison with the uniform weights}

Disconnected paths may rejoin outside the box, and distant holes may affect the charge inside. Since $g$ is of order $1/T$, a small probability alone need not suffice. Retaining disconnection in a smaller box gives the crucial factor $w_{i+40}$ in~\eqref{eq:hard}.

\begin{proposition}\label{prop:charge}
Uniformly over \eqref{eq:band}, $\Gamma(\mathbf y)/g\to1$ as $t\downarrow0$.
\end{proposition}

\begin{proof}
Fix $\lambda$ as in Lemma~\ref{lem:displaced}. For each fixed $i\ge100$
we will prove
\begin{align}
 w_i(\mathbf y)&=w_i+E,\qquad \Gamma(\rho)\le w_i(\rho)+E,
       \label{eq:easy}\\
 w_i(\rho)-\Gamma(\rho)&\le C_i T^{-\delta/2} w_{i+40}+E .
       \label{eq:hard}
\end{align}
We work uniformly in the strength at zero, surviving neighbor and assignment. Offset pairs in Lemma~\ref{lem:ann} list inner then outer radii. Larger offsets mean smaller radii. Independence and bounded masses allow successive applications to several arms.

For the equality in \eqref{eq:easy}, fix $P$ and apply the lemma
at $(i-1,i-3)$ to the two arms in $J$, with exterior root zero.
The exterior masses are exactly one, leaving uniform weights in
the inner test. Read $P\cap B_{R_i}$ by paths inside $B_{R_{i-4}}$,
at cost $E$ by Lemma~\ref{lem:loc}. Apply Lemma~\ref{lem:ann}
to the arms generating $P$ at $(i-5,i-8)$ with exterior root zero,
and undo localization with the uniform weights. For the upper bound
relax global disconnection to $A_{R_{i+10}}$ and restore holes
beyond $R_i$. The distant change estimate in Lemma~\ref{lem:loc}
costs a multiplier $1+E$ on each arm for this nonnegative test.

For~\eqref{eq:hard} first extend disconnection to the entire graph $\mathcal D_i$, then pass to $\mathcal D_\infty$. In both errors retain $A_{r_{50}}$, writing $r_j=R_{i+j}$.

\emph{The two exterior tests.}
For the first cost, by Lemma~\ref{lem:detector} we may require $O$
with $(m,l,M,R)=(r_{13},r_{12},r_{11},r_{10})$ up to error $E$.
For the second, it suffices to count global disconnections in ${\mathcal D}_i$
where at least one start component hits $P$ beyond $r_0$. Indeed,
fix both disjoint components with their counts and labels. For their
union $C$, the remaining factor is $(Z_{{\mathcal D}_i-C}/Z_{{\mathcal D}_i})^2$, with
$Z$ the sourceless current partition function. Further deletions
missing $C$ only increase this factor. The derivative of
$\log(Z_{\mathcal D}/Z_{{\mathcal D}-C})$ in any coupling is nonnegative by Griffiths'
inequality, and the internal counts are unchanged. Thus for the
second cost we may require just a path in the contact sum from
$r_{13}$ to $P\setminus B_{r_0}$ staying at radius at least $r_{13}$,
by taking the last exit before the hit.

\emph{Separating the tests.}
With $P$ fixed, restore only those holes with
$r_{40}<|v|\le r_{16}$. The changed bonds are separated from both
observed edge sets, inside $r_{50}$ and outside $r_{13}$. Hence
Lemma~\ref{lem:loc} costs a multiplier $1+E$ per arm. Restoring
all holes out to $r_0$ here would change edges read by the
exterior test. The retained outer holes are
\[
 H_P=P_-\cap\{v:r_{16}<|v|\le r_0\}.
\]
Apply Lemma~\ref{lem:ann} to the contact arms at $(i+39,i+17)$.
The inner factor $F(P)$ is the mass of $A_{r_{50}}$ with uniform
weights on ${\mathcal D}_{i+40}$ for this strength and assignment. It includes
survival of $e$. The exterior factor is on the full graph minus
$H_P$. Put $a=r_{42}e_2$, $\bar a=-a$. Both are inside the inner
cutoff and their mutual distance is of order $R_{i+42}$.

\emph{Loss from extending disconnection.}
Choose exterior roots $a,\bar a$. On the exterior graph the mass
of $O$ is at most that of global connection plus $E$ by
\eqref{eq:detector}. For fixed surviving endpoints the latter mass
before weighting is the half deficit. By Lemma~\ref{lem:mon} it is
bounded by its full-graph value. Missing endpoints contribute
zero. Thus the exterior factor is $O_i(T^{-\delta/2})$ by
\eqref{eq:move} and Lemma~\ref{lem:displaced}.

\emph{Loss from further deletions.}
Choose both exterior roots at $a$. A witnessing contact path
outside the component of $a$ would give a neutral crossing between
$r_{13}$ and $r_0$, costing $E$. Enlarge the target to
$S=P\setminus B_{r_{16}}$, which contains every vertex in $H_P$.
For this target the hit mass on the graph missing $H_P$ is at most
the full-graph hit mass. Indeed total mass decreases upon deletion.
On avoidance of $S$, fix the entire component of $a$ in the full
graph with its counts and both terminals. It misses all deleted
vertices, so its mass increases by the partition ratio argument
above. Subtract the avoidance masses. This comparison uses the
inclusion $H_P\subset S$ and requires no association inequality
for current counts.

We now have an independent full-graph component at $a$ tested
against $S$. Enlarge $S$ to the sites beyond $r_{16}$ connected
in the sum generating $P$ to radius $r_{17}$ by paths staying at
radius at least $r_{17}$. Every site of $S$ has such a path by
last exit. This enlarged target uses only exterior counts of
the first two arms. The inner factor $F(P)$ reads $P$ only up
to $r_{40}$. Determine that part by paths inside $r_{35}$,
at cost $E$. Apply Lemma~\ref{lem:ann} to the arms generating $P$
at $(i+34,i+18)$ with both exterior roots at $\bar a$, then undo
localization in the inner mean. An exterior path to the enlarged
target off the component of $\bar a$ would give a neutral crossing
from $r_{17}$ to $r_{16}$. By Lemma~\ref{lem:loc} this costs $E$.
The remaining hit requires the two independent components at
$a,\bar a$ to intersect. Again \eqref{eq:move} and
Lemma~\ref{lem:displaced} bound the exterior factor by
$O_i(T^{-\delta/2})$.

For the first cost the same replacement of the arms generating
$P$ applies with no exterior test and exterior roots zero. In both
cases the inner expectation of $F(P)$, integrated and summed, is
exactly $w_{i+40}$. This proves \eqref{eq:hard}.

For $\rho=h$, \eqref{eq:charge}--\eqref{eq:hard} yield
$g-E\le w_i\le g+C_iT^{-\delta/2} w_{i+40}+E$.
Choose an integer $m>2/\delta$. On these $m$ steps use common bounds $d=CT^{-\delta/2}\le1$ for the multiplier and $\eta=O(T^{-2})$ for all errors. Iteration gives
\[
 w_i\le (1+md)(g+\eta)+d^m w_{i+40m}.
\]
The last term is $o(T^{-1})$. Since $g\sim1/(3bT)$, we get $w_i/g\to1$ at both $i$ and $i+40$. The same bounds now give
$|\Gamma(\mathbf y)-g|\le |w_i-g|+d\,w_{i+40}+2\eta=o(g)$ uniformly.
\end{proof}

\subsection{The critical limit}

\begin{proof}[Proof of \eqref{eq:star} in Theorem~\ref{thm:main}]
Let $X_j/L\to x_j$ with the $x_j$ distinct, and take
$n=\log L$, $t=L^{-2}n^{-10}$. Then $T=2n+10\log n$.
The estimate $0\le G_0(y)-G_t(y)\le Ct(1+T)$ from the proof of Proposition~\ref{prop:pair} gives, with~\eqref{eq:pair},
\[
 G_t(y)=(A+o(1))|y|_2^{-2}\qquad
       (L/n^2\le |y|\le Ln^2),
\]
since $t(1+T)L^2n^4=o(1)$. By Lemma~\ref{lem:mon} and Griffiths'
inequality for the four-spin function,
\[
 0\le I_0(X)-I_t(X)\le \tfrac12(W_0(X)-W_t(X))
       \le C L^{-2}t(1+T)=o(L^{-4}/n).
\]

In \eqref{eq:charge}, marks with some $|X_j-z|<L/n^2$ contribute
$O(L^{-6}(L/n^2)^2)$ by the uniform bound on $\Gamma$ and
the infrared bound on the four legs. If some $|X_j-z|>Ln^2$ then
all four distances are comparable, and dyadic shells contribute
$O((Ln^2)^{-4})$ in total. Both errors are $o(L^{-4}/n)$.
Every other mark satisfies \eqref{eq:band}, since
$t^{-1/2}=Ln^5$ and the mutual separations are at least $cL$.
There Proposition~\ref{prop:charge} applies uniformly.

Using $ng\to1/(6b)$, the resulting Riemann sum gives
\[
 n L^4 I_0(X)\longrightarrow
 \frac{A^4}{6b}\int_{\mathbb R^4}\prod_{j=1}^4 |x_j-v|_2^{-2}\,d^4v .
\]
Indeed, in the rescaled sum the regions within $\epsilon$ of a
pole cost $O(\epsilon^2+L^{-2})$ and the tail beyond radius $M$
costs $O(M^{-4})$, uniformly on compact sets of separated
configurations. Away from these regions the kernels converge
uniformly. Finally
\[
 L^4W_0(X)\longrightarrow
 A^2\sum_{ij\mid kl}(|x_i-x_j|_2\,|x_k-x_l|_2)^{-2}.
\]
Since $1-Q_L=2I_0/W_0$ and $b=\pi^2 A^2$, division gives
\eqref{eq:star}. The tail estimates give continuity off the diagonals, so subsequence extraction proves compact uniformity.
\end{proof}

\section{The global maximum and the effect of changes in shape}\label{sec:shape}

Inversion turns the normalized integral into an average of weighted harmonic means.

\subsection{From four points to three positive numbers}

Translate $x_4$ to zero and invert by $v\mapsto v/|v|_2^2$. The Jacobian $|v|_2^{-8}$ cancels the four factors of $|v|_2^2$. The integral and $S$ share a factor $\prod_{i=1}^3|x_i|_2^{-2}$. The remaining triangle has vertices $z_i=x_i/|x_i|_2^2$ and inverse squared sides given, up to permutation, by $Y_i\prod_{j=1}^3|x_j|_2^2$.

For $u_1,u_2>0$, $u_3=1-u_1-u_2>0$, put $a_i=u_j u_k$ for $\{i,j,k\}=\{1,2,3\}$ and $M=\sum_i a_i$. Denote this simplex by $\Delta$ and use $du=du_1\,du_2$. We claim that
\begin{equation}\label{eq:simplex}
  \mathcal C=\frac1{3S}\int_\Delta\frac{du}{\sum_i a_i/Y_i}.
\end{equation}
Indeed, write each of the three inverse squares as $\int_0^\infty \exp(-s_i|v-z_i|_2^2)\,ds_i$ and put $s_i=\tau u_i$. Tonelli's theorem applies. Completing the square gives the Gaussian integral
\[
  \frac{\pi^2}{\tau^2}
  \exp\left(-\tau\sum_{j<k}u_j u_k|z_j-z_k|_2^2\right).
\]
The Jacobian is $\tau^2$. Integrating over $\tau$ and using the common factor above proves~\eqref{eq:simplex}. The formula extends to arbitrary positive $Y_i$ because $1/M$ is integrable. Near a vertex it grows at most as the reciprocal of the distance to that vertex.

\subsection{A two-sided inequality}

\begin{proof}[Proof of maximality and \eqref{eq:stab}]
Let $w_i=a_i/M$, $h=(\sum_iw_i/Y_i)^{-1}$ and $m=\sum_iw_iY_i$. Permutation symmetry gives
\[
  \mathcal C_{\rm eq}-\mathcal C
    =\frac1{3S}\int_\Delta\frac{m-h}{M}\,du,
 \qquad \mathcal C_{\rm eq}=\frac19\int_\Delta\frac{du}{M}.
\]
The two least-squares identities
\[
 m-h=\min_{r\in\R}\sum_i w_i\frac{(Y_i-r)^2}{Y_i},
 \qquad
 \sum_{i<j} w_i w_j(Y_i-Y_j)^2=\min_{r\in\R}\sum_iw_i(Y_i-r)^2
\]
follow by completing the square, with minimizers $h$ and $m$ respectively. Bounding each denominator $Y_i$ by the largest or smallest one reduces both sides of the comparison to a single integral.

For each $i\ne j$ the integral $\int_\Delta a_i a_j M^{-3}\,du$ is the same. Their sum over the three unordered pairs is
\[
 \int_\Delta \frac{u_1u_2u_3}{M^3}\,du=\frac12.
\]
To see this, map the simplex to itself by $u_i\mapsto (1/u_i)/\sum_j(1/u_j)=a_i/M$. This is an involution. In coordinates $\log(u_1/u_3),\log(u_2/u_3)$ it is negation, and the area element in these coordinates is $u_1u_2u_3$ times Lebesgue measure. Thus its absolute Jacobian in simplex coordinates is $\prod_i(a_i/M)/\prod_i u_i=u_1u_2u_3/M^3$. Its integral is the area of $\Delta$.

Each of the three integrals is therefore $1/6$. Substitution gives~\eqref{eq:stab} with $\mathcal C_*=\mathcal C_{\rm eq}$. Equality at the maximum occurs precisely when all three opposite products agree. After inversion this says exactly that the three finite points form an equilateral triangle. The same inversion at a vertex of a regular tetrahedron gives an equilateral triangle, and any two such triangles are related by a similarity. Inverting back proves the conformal characterization in Theorem~\ref{thm:main}.
\end{proof}

\subsection{The value at the maximum}

\begin{proof}[Proof of \eqref{eq:max}]
The symmetric triangle value is known~\cite[(45)]{DT}. To check the normalization, in $\mathcal C_{\rm eq}$ put $u_1=st$, $u_2=(1-s)t$. The Jacobian $t$ cancels the factor $t$ in $M=t[1-(1-s+s^2)t]$. Integrating in $t$ and using $s\leftrightarrow1-s$ gives
\[
 \mathcal C_*=\frac{2}{9}\int_0^1\frac{-\log s}{1-s+s^2}\,ds
 =\frac4{9\sqrt3}\sum_{k\ge1}\frac{\sin(k\pi/3)}{k^2}.
\]
The coefficients of $s^{k-1}$ in the reciprocal denominator are $2\sin(k\pi/3)/\sqrt3$. Their boundedness and $\int_0^1(-\log s)s^{k-1}\,ds=1/k^2$ justify termwise integration. For a rational check of the decimal, expand in $s(1-s)\le1/4$ instead. With $H_m=\sum_{j=1}^m1/j$, differentiation of the beta integral gives
\[
 0<\mathcal C_*-\frac29\sum_{k=0}^{N-1}
 \frac{H_{2k+1}-H_k}{(2k+1)\binom{2k}{k}}
 \le\frac8{27}\,4^{-N}.
\]
At $N=100$ the two rational endpoints agree through 56 places after the decimal point. This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\newpage
\section{What the correction measures}

Under Theorem~\ref{thm:main}'s lattice hypotheses the Gaussian prediction overestimates the four-spin correlation. The model-dependent amplitude cancels, leaving a slow logarithmic decay with a measurable dependence on shape.

The square in Figure~\ref{fig:geometry} provides a simple check. For unit side length the three parameters are $1,1,1/4$ in some order. Take the exceptional index to be 2. In~\eqref{eq:simplex} put $t=u_1+u_3$ and $w=u_1-u_3$. The reciprocal denominator is $1/(t-w^2)$ and the Jacobian is $1/2$. Integrating in $t$ first gives
\[
  \mathcal C_{\rm square}=\frac4{27}\int_0^1\log\frac{1-w^2}{w-w^2}\,dw
    =\frac{8\log 2}{27}.
\]
Thus the leading relative deficit at a regular tetrahedron is about $27\%$ larger than at a square. For any two separated limiting shapes with different coefficients, the larger coefficient eventually gives the smaller $Q_L$. The theorem supplies no crossover scale or exact optimizer at finite $L$, and it does not cover colliding rescaled points.

\paragraph{Formal verification and reproduction.}
The Lean companion~\cite{companion} proves the simplex maximum, equality cases, stability bounds and Jacobian integral. It also checks the reduction to a logarithmic integral, its truncation bound, and the iteration and limit arguments given their estimates. The lattice currents, critical pair limit, spatial sums, reduction to the simplex and Clausen evaluation remain written proofs. Zahid's scalar theorem and separate annulus proof~\cite{Zcode} were not replayed. A Python check encloses the constants by rational arithmetic.

\paragraph{Methodology.}
K. H\"ubner directed the project. OpenAI Codex was used extensively to develop arguments, search for prior work, draft and revise the text, implement Lean proofs and run internal checks. This manuscript is primarily AI-generated. Internal checks do not constitute independent peer review.

\begingroup\fontsize{9.5}{11}\selectfont\setlength{\parskip}{0pt}\titlespacing*{\section}{0pt}{8pt}{5pt}

\endgroup
\end{document}